\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[a4paper,margin=32mm,headheight=14pt]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={The largest irreducible character degree in Galois extensions of bounded root discriminant}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathcal P}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\norm}{\mathrm N}
\newcommand{\pl}{\mathbb P}
\DeclareMathOperator{\rd}{rd}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Stab}{Stab}
\newcommand{\cc}{c_{\infty}}
\newcommand{\err}{\mathcal E}
\newcommand{\sqlog}[1]{\log^2(2#1)}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\allowdisplaybreaks[1]
\title[Character degrees and root discriminants]{The largest irreducible character degree in Galois extensions of bounded root discriminant}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{17 December 2026}

\hypersetup{pdfauthor={Wenxuan Chen},pdftitle={The largest irreducible character degree in Galois extensions of bounded root discriminant}}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip9pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip10pt}
\makeatother
\begin{document}
\begin{abstract}
For a Galois extension $L/K$ of degree $M$, let $b$ be the largest
irreducible complex character degree of $\Gal(L/K)$. We prove
$b\gg\log M/([K:\Q](1+\log\rd L))$ with an absolute constant.
For fixed $K$, the lower limit of $b/\log M$ as $M\to\infty$ over
extensions with $\rd L\le R$ is asymptotic to $1/([K:\Q]\log R)$
as $R\to\infty$. The lower bound uses stabilizers of linear characters.
Nested towers of ray class fields of constant root discriminant give
the upper bound. We also determine a sharp threshold for concentration
of Plancherel mass at the largest degree.
\end{abstract}
\maketitle
\markboth{Character degrees and root discriminants}{Character degrees and root discriminants}

\section{Introduction}

Let $L/K$ be a finite Galois extension of number fields. Put
\[
 k=[K:\Q],\qquad G=\Gal(L/K),\qquad M=|G|,\qquad
 b=b(L/K)=b(G)=\max_{\chi\in\Irr(G)}\chi(1).
\]
Characters are complex, and all logarithms are natural unless a base is
indicated. For a number field $E$ of absolute discriminant $|\Delta_E|$
write $\rd E=|\Delta_E|^{1/[E:\Q]}$ and $S_E=\log\rd E$.
For $R\ge 1$ define
\begin{equation}\label{eq:def}
 f_K(R)=\lim_{X\to\infty}\,
 \inf_{\substack{L/K\ {\rm finite\ Galois}\\{}[L:K]\ge X,\ \rd L\le R}}
       \frac{b(L/K)}{\log [L:K]} .
\end{equation}
For $X>1$ these infima are nondecreasing, with $\inf\varnothing=+\infty$.
Write $S=\log R$ and set
\[
 \cc=\gamma+\log(4\pi),\qquad Y(S)=S^{1/3}(\log S)^{2/3}\quad(S>1),
\]
where $\gamma$ is Euler's constant.

\begin{theorem}\label{thm:main}
For every finite Galois extension $L/K$ one has
\begin{equation}\label{eq:global}
 b(L/K)\gg \frac{\log [L:K]}{[K:\Q](1+\log\rd L)}
\end{equation}
with an absolute implied constant. For every $K$ and $S>\cc$,
\begin{equation}\label{eq:lower}
 k f_K(e^S)\ \ge\ \frac{1}{S-\cc}.
\end{equation}
For $0\le S\le\cc$ one has $f_K(e^S)=+\infty$.
For each fixed $K$ there is a constant $C_K>0$ such that, for every
sufficiently large $S$ in terms of $K$,
\begin{equation}\label{eq:upper}
 k f_K(e^S)\ \le\ \frac{1}{S-S_K-C_KY(S)} .
\end{equation}
In particular,
\begin{equation}\label{eq:main}
 \lim_{R\to\infty}[K:\Q]\,(\log R) f_K(R)=1 .
\end{equation}
\end{theorem}

For each such $K,S$ the upper bound holds along a nested tower
$L_1\subsetneq L_2\subsetneq\cdots$ of Galois extensions of $K$.
All its layers are everywhere unramified over a common number field
containing $K$. They have the same root discriminant. The tower can
depend on $S$. The constant in \eqref{eq:main} concerns the order of
limits in \eqref{eq:def} and \eqref{eq:main}. The bounds leave a gap
for a prescribed large $R$, including the size of the next term.

\subsection{Earlier work}
Rouse and Thorne \cite[Theorems 1.1 and 1.2]{RT} studied this maximum.
Writing $D=[L:\Q]=kM$, they obtained, for $D$ sufficiently large,
\[
 b\ \ge\ \frac{1}{\log\rd L}
       \left(c_1\frac{\log\log D}{\log\log\log D}-\log k\right)
\]
and, assuming Artin holomorphy and the generalized Riemann hypothesis
(GRH) for Artin $L$-functions,
\[
 b\ \ge\ c_2\frac{(\log D)^{1/5}}{(\log\rd L)^{2/5}k^{3/5}},
\]
with positive absolute constants $c_1,c_2$. For fixed $K$ and bounded
root discriminant, \eqref{eq:global} gives the full power of $\log M$
unconditionally. Their first proof passes to an abelian subgroup of
index at most $(b!)^2$. A polynomial bound for this index is available
by work of Cossey, Halasi, Mar\'oti and Nguyen \cite{CHMN}. The
additional step here is to pass from this subgroup to a large
\emph{abelian quotient} of a subgroup of index at most $b$. It is this
last index that multiplies the logarithm of the root discriminant.

The existence of some towers with $b=O(\log M)$ also follows from
earlier work on class groups. In the construction of Hajir and Maire
\cite[proof of Proposition 3.2, (3.1), and proof of Theorem 1.1(iii)]{HM},
one can take fields $E_i$ Galois over $\Q$ with constant root
discriminant and $p$-class rank $\gg [E_i:\Q]$. Indeed the prescribed
splitting set over the cyclic ground field is invariant over $\Q$,
so one can take normal closures inside the maximal unramified extension
with the prescribed splitting before making their fixed cyclic base
change. The Hilbert $p$-class fields $H_i$ of the $E_i$ are then
Galois over $\Q$ and nested by unramified base change. They satisfy
\[
 b(H_i/\Q)\le [E_i:\Q]\ll\log[H_i:E_i].
\]
The first inequality follows by inducing linear characters. The
construction below controls the coefficient as the allowed root
discriminant increases. It makes the product of local unit group orders
large while keeping their common exponent small.

\subsection{Varying the base field}
Let $H$ denote the normal closure of $K/\Q$ and $h=[H:\Q]$.
For $S>1$ put
\[
 \err(S,h)=Y(S)+\log(2h)\log\log(4h).
\]
The next result records the dependence on the base field. The inner
limit in \eqref{eq:def} is taken separately for each pair $(K,R)$.

\begin{theorem}\label{thm:vary}
Along any sequence $S\to\infty$ with $K$ allowed to vary, the relation
$k S f_K(e^S)\to1$ implies $S_K=o(S)$ unconditionally.
Suppose that $S_K\le S/2$ and $\err(S,h)=o(S)$. Using the extended
Riemann hypothesis for Dedekind zeta functions (ERH) in the form
of the external theorem \cite{ERH}, we have, for an absolute $C>0$
and all sufficiently large terms,
\begin{equation}\label{eq:moving}
 k f_K(e^S)\ \le\ \frac{1}{S-S_K-C\err(S,h)} .
\end{equation}
Consequently, with this input and $\err(S,h)=o(S)$, the condition
$S_K=o(S)$ is also sufficient.
\end{theorem}

For example, $k\log^2(2k)=o(S)$ suffices for the restriction on $h$,
since $h\le k!$. Section~\ref{sec:vary} identifies the fields for
which ERH is used. Theorems~\ref{thm:main} and~\ref{thm:rigidity}
are independent of this input.

\subsection{The largest degree and the rest of the distribution}
Give $\Irr(G)$ its Plancherel probability $\pl_G(\chi)=\chi(1)^2/|G|$.
For $M>1$ and $S\ge S_L$ write
\[
 D(S)=\max\{1,S-\cc\},\qquad \lambda=\frac{k b D(S)}{\log M}.
\]
The following threshold concerns individual fields. Both $K$ and $S$
may vary. When $S\to\infty$ and $\lambda$ is bounded, replacing $D(S)$
by $S$ changes $\lambda$ by $o(1)$.

\begin{theorem}\label{thm:rigidity}
Fix $\varepsilon>0$. If $M$ is sufficiently large and
$\lambda\le 2-\varepsilon$, then $G$ has a unique abelian subgroup
of index $b$. It is characteristic, and every irreducible character of degree $b$
is induced from a linear character of this subgroup. Moreover,
\begin{equation}\label{eq:rigid}
 \pl_G\{\chi(1)<b\}\le M^{-1+\lambda/2+o(1)}
\end{equation}
with a uniform error as $M\to\infty$.
For each fixed $K$, the towers proving \eqref{eq:upper} satisfy
\begin{equation}\label{eq:sharp-tail}
 \pl_{G_i}\{\chi(1)<b_i\}
     = M_i^{-1/2+O_K(Y(S)/S)}
\end{equation}
for all sufficiently large $S$, after discarding finitely many layers.
There are also examples over $\Q$ with $\lambda\to2$ and
$\pl_G\{\chi(1)<b\}\to 1/3$.
\end{theorem}

Thus the exponent $-1/2$ at the limiting scale $\lambda\to1$ is
attained, and the threshold $2$ for concentration is sharp.
We prove the finite group estimates first, then bound abelian extension
degrees. Sections~\ref{sec:primes} and~\ref{sec:towers} construct the
towers. The last two sections treat changing base fields and the
threshold in Theorem~\ref{thm:rigidity}.

\section{Counting characters by abelian sections}\label{sec:groups}

For a finite group $G$ and real $r\ge1$ write
\[
 B_G(r)=\max_{[G:V]\le r}|V^{\ab}|,\qquad V^{\ab}=V/V',\qquad
 \alpha_G(r)=\frac{1}{|G|}\sum_{\substack{\chi\in\Irr(G)\\ \chi(1)\le r}}
                      \chi(1)^2 .
\]
Here $V'$ denotes the derived subgroup. The function $B_G$ is the
abelianization growth function of Sabatini \cite{Sab}. Jezernik
\cite[Theorem 1.4]{Jez} compares the number of irreducible characters
of degree at most $r$ with $B_G(r)$ in terms of $r$ and the number of
generators. We use the largest character degree as the
parameter in the error term. At $r=b(G)$ the logarithm of our error
factor is $o(b(G))$ as $b(G)\to\infty$.

\begin{lemma}\label{lem:central}
If $C$ is a central subgroup of a finite group $U$ and $[U:C]=n$,
then
\[
 |C\cap U'|\le \prod_{p^a\parallel n}p^{a(a-1)/2}
             \le \exp\bigl(O(\sqlog n)\bigr).
\]
\end{lemma}
\begin{proof}
Fix a prime $p$ dividing $|U|$, choose a Sylow $p$-subgroup $P$ and
put $C_p=C\cap P$. Then $C_p$ is the Sylow $p$-subgroup of $C$ and
$[P:C_p]=p^a$ with $a=v_p(n)$. For $z\in C_p\cap U'$ and a linear
character $\theta$ of $P$, the determinant of $\Ind_P^U\theta$ is
trivial on $z$. Centrality shows that this determinant at $z$ equals
$\theta(z)^{[U:P]}$. Hence $\theta(z)=1$, so $z\in P'$.

Take a chain $C_p=P_0<P_1<\cdots<P_a=P$ with successive indices $p$.
For $V=P_j$, $W=P_{j+1}=\langle V,x\rangle$, the subgroup $V$ is
normal in $W$. In $W/V'$ the commutators with $x$ of elements of
$V/V'$ form the image of an endomorphism of this abelian group. The
image is $W'/V'$ since factoring it out makes $W/V'$ abelian.
The kernel contains the image of $C_p$, so $[W':V']\le p^j$.
Multiplying gives $|P'|\le p^{a(a-1)/2}$, also valid when $a=0$.
Taking the product over $p$ proves the claim.
\end{proof}

Let $A$ be an abelian normal subgroup of index $m$ in $G$. The
conjugation action on $\widehat A=\operatorname{Hom}(A,\C^\times)$
factors through $G/A$. If $A\le V\le G$, then
\begin{equation}\label{eq:fixed}
 |\widehat A^V|=|A/[A,V]|
       \le |V^{\ab}|\exp\bigl(O(\sqlog m)\bigr).
\end{equation}
Indeed, $A/[A,V]$ is central in $V/[A,V]$, with index at most $m$.
Its image in the abelianization has size at most $|V^{\ab}|$ and
Lemma~\ref{lem:central} bounds the kernel. There are at most
$\exp(O(\sqlog m))$ possibilities for $V$, since a subgroup of $G/A$
can be generated by at most $\lfloor\log_2 m\rfloor$ elements.

\begin{proposition}\label{prop:sections}
For every finite group $G$, with $b=b(G)$, and $1\le r\le b$,
\begin{equation}\label{eq:two}
 \max_{[G:V]\le r}[G:V]|V^{\ab}|
 \ \le\ |G|\alpha_G(r)\ \le\
 B_G(r)\exp\bigl(O(\sqlog b)\bigr).
\end{equation}
In particular,
\begin{equation}\label{eq:group}
 \log|G|\le \log B_G(b)+O(\sqlog b).
\end{equation}
All constants are absolute.
\end{proposition}
\begin{proof}
For the first inequality restrict the regular representation to $V$.
Each linear character occurs $[G:V]$ times. By Frobenius reciprocity,
every irreducible character of $G$ lying above it occurs in its induction
and has degree at most $[G:V]$. Thus all these linear summands belong
to the part counted by $|G|\alpha_G(r)$.

For the upper bound take a characteristic abelian subgroup $A$ with
$m=[G:A]\le b^{12}$, as given in the paragraph following Theorem~8 of
\cite{CHMN}. If $\theta\in\widehat A$ occurs in the restriction of
$\chi\in\Irr(G)$, then all its conjugates occur. Hence
\[
 [G:\Stab_G(\theta)]\le\chi(1).
\]
Every $\theta$ occurs in some such restriction. In the regular
representation each $\theta$ has multiplicity $m$. It follows that
\[
 |G|\alpha_G(r)
 \le m\,\#\{\theta\in\widehat A:[G:\Stab_G(\theta)]\le r\}
 \le m\!\!\sum_{\substack{A\le V\le G\\{}[G:V]\le r}}|\widehat A^V|.
\]
Apply \eqref{eq:fixed} and the subgroup count following it.
Taking $r=b$ gives \eqref{eq:group}.
\end{proof}

The proof needs a polynomial bound for $m$ only to control the error.
In particular, the intermediate fields used below have degree at most
$kb$ over $\Q$, even when $m$ is much larger than $b$.

\section{Abelian extensions and the lower bound}\label{sec:abelian}

We need an estimate that remains valid as the ground field of an
abelian extension changes. The uniform part will also quantify the
effect of a large discriminant of the base field.

\begin{proposition}\label{prop:abelian}
Let $T/E$ be a finite abelian extension, $d=[E:\Q]$, and $S\ge S_T$.
Then, with an absolute constant,
\begin{equation}\label{eq:elementary}
 \frac{\log[T:E]}{d}\le S-\tfrac12 S_E+O(\log(2+S)).
\end{equation}
If $S$ stays bounded and $d\to\infty$, then
\begin{equation}\label{eq:asymp}
 \frac{\log[T:E]}{d}
 \le S-\cc-(1-\log 2)\frac{r_1(E)}d+o(1),
\end{equation}
where $r_1(E)$ counts real embeddings. The error tends to zero uniformly
for $S$ in each bounded interval.
\end{proposition}

\subsection{Inertia and conductors}
At a finite place $v$ of $E$ let $q=\norm v$, let $s_v$ be the order
of inertia and let $\bar a_v$ be the mean conductor exponent over all
characters of $\Gal(T/E)$. By local reciprocity the local units map
onto inertia. The restrictions of the global characters to inertia
run uniformly over its dual, since characters of a subgroup of a
finite abelian group extend. One of the $s_v$ restrictions has
conductor exponent zero, and for $j\ge1$ at most $(q-1)q^{j-1}$ have
exponent at most $j$, by counting units modulo $v^j$.
We use the conductor--discriminant formula and the local description
of conductors as in \cite[Theorem 5.8 and Section 7]{Conrad}.

For $s_v>1$, let $a$ be the least positive integer with
$s_v\le(q-1)q^{a-1}$. Summing the probabilities of exceeding
$j=0,\ldots,a-1$ gives
\[
 \bar a_v\ge a-\frac{1+\sum_{j=1}^{a-1}(q-1)q^{j-1}}{s_v}
           = a-\frac{q^{a-1}}{s_v}.
\]
The number $z=s_v/q^{a-1}$ belongs to $[(q-1)/q,q-1]$.
The derivative of $\log(z/q)+(\log q)/z$ is $(z-\log q)/z^2$,
and the two endpoint values agree. We obtain
\begin{equation}\label{eq:local}
 \log s_v-\bar a_v\log q\le
 \delta(q):=\log(1-1/q)+\frac{\log q}{q-1}.
\end{equation}
Here $\delta(2)=0$, and $\delta(q)\ge0$ for $q\ge3$ since
$(q-1)\log(1+1/(q-1))\le1$. Also $\bar a_v\ge1-1/s_v$.
Consequently,
\begin{equation}\label{eq:budget}
 \sum_v\bar a_v\log\norm v=d(S_T-S_E),\qquad
 \sum_{s_v>1}\log\norm v\le 2dS .
\end{equation}

Write $h_E$ for the ordinary class number. The quotient of
$\Gal(T/E)$ by the subgroup generated by the finite inertia groups
has order at most the narrow class number, hence at most $2^{r_1(E)}h_E$.
Combining this with \eqref{eq:local} and \eqref{eq:budget} yields
\begin{equation}\label{eq:master}
 \log[T:E]\le d(S-S_E)+r_1(E)\log 2+\log h_E+
                      \sum_{s_v>1}\delta(\norm v).
\end{equation}

\subsection{An estimate uniform in the field}
For $Z\ge2$ the terms of norm exceeding $Z$ in the last sum are at
most $2dS/(Z-1)$. For the remaining terms, grouping by rational primes
and using $\sum_{v\mid p}[\OO_E/v:\F_p]\le d$ gives
\[
 \sum_{\norm v\le Z}\delta(\norm v)
    \le d\sum_{p\le Z}\frac{\log p}{p-1}\ll d\log Z
\]
by Chebyshev's estimate and partial summation. Take $Z=2+S$.
By Minkowski's theorem every ideal class has an integral representative
of norm at most $2^d|\Delta_E|^{1/2}$. For
$\sigma=1+(1+S)^{-1}$, counting these ideals gives
\[
 h_E\le (2^d|\Delta_E|^{1/2})^\sigma\zeta_E(\sigma),
 \qquad \zeta_E(\sigma)\le\zeta(\sigma)^d\le(2+S)^d.
\]
Since $S_E\le S$, substitution in \eqref{eq:master} proves
\eqref{eq:elementary}.

\subsection{The constant for bounded root discriminant}
We prove \eqref{eq:asymp} along an arbitrary sequence with $S$ bounded
and $d\to\infty$. Pass to a subsequence with strictly increasing
degrees and limits
\[
 S_E\to s,\qquad r_1(E)/d\to u,\qquad r_2(E)/d\to v,\qquad
 N_q(E)/d\to\beta_q ,
\]
where $r_2(E)$ counts pairs of complex embeddings and, for each prime
power $q$, $N_q(E)$ counts prime ideals of norm $q$. Such a subsequence
exists by diagonal selection.
We have $u+2v=1$, and Minkowski's discriminant bound gives $s>0$.
Thus the fields form an asymptotically exact family in the sense of
Tsfasman and Vl\u{a}du\c{t}, with their genus
$g_E=\tfrac12\log|\Delta_E|$ satisfying $g_E/d\to s/2$.
Put
\[
 A=\frac{1+\cc}{2}u+\cc v=\frac{\cc+u}{2}.
\]
Their unconditional basic inequality \cite[Proposition 3.1]{TV},
multiplied by $s/2$, gives
\begin{equation}\label{eq:basic}
 A+\sum_q \beta_q\,2\log q\sum_{j\ge1}\frac1{q^j+1}\le \frac{s}{2}.
\end{equation}

We use the accompanying class number estimate
\cite[Proposition 7.1]{TV}. To make its unconditional input explicit,
we give the deduction from Zimmert's theorem on twin ideal classes
\cite{Zim}, in the form recorded in \cite[(5.1), (5.4)]{Odl}.
At least half of the ordinary ideal classes contain an integral ideal
of norm at most $B_E$, where
\[
 \log B_E=\tfrac12\log|\Delta_E|-\tfrac{1+\cc}{2}r_1(E)
                              -\cc r_2(E)+o(d).
\]
Indeed the theorem gives one such class in each pair under an
involution of the class group. For each fixed $\sigma>1$ we have
$h_E\le2 B_E^\sigma\zeta_E(\sigma)$. For this $\sigma$, the Euler
product gives $d^{-1}\log\zeta_E(\sigma)$ tending to
$\sum_q\beta_q\log(1-q^{-\sigma})^{-1}$ by dominated convergence,
using $N_q(E)\le d$. Letting $\sigma$ decrease to $1$ after passing
to the limit gives
\begin{equation}\label{eq:class}
 \limsup\frac{\log h_E}{d}\le \frac{s}{2}-A+
                         \sum_q\beta_q\log\frac{q}{q-1}.
\end{equation}
The series at $1$ converges by \eqref{eq:basic}, since
\[
 \log\frac{q}{q-1}\le \frac{\log q}{q-1}
               \le 2\log q\sum_{j\ge1}\frac1{q^j+1}.
\]
The first inequality follows from $\delta(q)\ge0$.

For the last sum of \eqref{eq:master}, use $\delta(q)\ge0$ up to a
fixed cutoff $Z$ and the tail bound $2dS/(Z-1)$ above it. Letting
$Z\to\infty$ shows that its normalized upper limit is at most
$\sum_q\beta_q\delta(q)$. Adding to \eqref{eq:class} cancels the
logarithms of the Euler factors. We conclude that
\[
 \begin{aligned}
 \limsup\left(\frac{\log[T:E]}{d}-S\right)
 &\le -\frac{s}{2}+u\log 2-A+\sum_q\beta_q\frac{\log q}{q-1}\\
 &\le u\log 2-2A=-\cc-(1-\log 2)u .
 \end{aligned}
\]
The second line uses \eqref{eq:basic}. Any sequence violating
\eqref{eq:asymp} by a fixed positive amount would admit a subsequence
as above, proving the asserted uniformity.

\subsection{Passage to Galois groups}\label{subsec:passage}
For $V\le G$ put $E=L^V$ and $T=L^{V'}$. Then $T/E$ is abelian of
degree $|V^{\ab}|$, $d=k[G:V]$, and $S_K\le S_E\le S_T\le S$ by the
discriminant formula in a tower. Thus \eqref{eq:elementary} gives, for
an absolute $C_0>0$,
\begin{equation}\label{eq:cost}
 \log B_G(r)\le kr\bigl(S-\tfrac12 S_K+C_0\log(2+S)\bigr).
\end{equation}
In particular, \eqref{eq:group} with $S=S_L$ gives
$\log M\ll kb(1+S_L)$ since $\sqlog b\ll b$. This proves
\eqref{eq:global}.

For fixed $K,S$ and $M\to\infty$, we now know $b\to\infty$. For any
$\eta>0$, \eqref{eq:asymp} bounds $\log[T:E]$ by $d(S-\cc+\eta)$
once $d$ is sufficiently large. The remaining degrees contribute
$O_{S,\eta}(1)$ by \eqref{eq:elementary}. Hence
\[
 \log M\le kb\max(0,S-\cc+\eta)+O_{S,\eta}(1)+O(\sqlog b).
\]
Divide by $kb$ and let $\eta$ tend to zero after taking the upper
limit. This proves \eqref{eq:lower} and the assertion for $S\le\cc$.
Similarly \eqref{eq:cost} implies
\begin{equation}\label{eq:necessary}
 k f_K(e^S)\ge
 \frac{1}{S-\tfrac12 S_K+C_0\log(2+S)}\qquad(S\ge S_K).
\end{equation}
When $S<S_K$ the set in \eqref{eq:def} is empty. This proves the
necessary condition in Theorem~\ref{thm:vary}.

Even quadratic base fields illustrate the obstruction. For primes
$q\equiv1\bmod4$ tending to infinity, take $K=\Q(\sqrt q)$ and $S=\log q$.
Then $S_K=S/2$ and \eqref{eq:necessary} gives
$\liminf kS f_K(e^S)\ge4/3$. There are arbitrarily large admissible
extensions for every sufficiently large $q$. Indeed, take the compositum
with the layers of one fixed tower over $\Q$ constructed below.
All these layers have the same finite ramification set. For $q$ outside
it, coprimality of discriminants multiplies the root discriminants,
giving a bound of the form $C\sqrt q\le q$.

We record a uniform consequence for later use. For every $\eta>0$
there is a constant $C_\eta$ such that
\begin{equation}\label{eq:uniform}
 \log B_G(r)\le (1+\eta)krD(S)+C_\eta\qquad(r\ge1).
\end{equation}
For large $S$ this follows from \eqref{eq:cost}, with the threshold
depending only on $\eta$. For bounded $S$ use \eqref{eq:asymp} for
large $d$ and \eqref{eq:elementary} for the remaining $d$.

\section{Split primes and a common multiple of the integers \texorpdfstring{$p-1$}{p - 1}}
\label{sec:primes}

The tower will use two sets of primes. The prime divisors of an
integer $D_0$ will supply unramified quadratic extensions. A second
set $\PP$ will support the ray class moduli. We require $p\equiv1\bmod
D_0$ for $p\in\PP$ so that these primes split in the quadratic
extensions. We also require all $p-1$ to divide one integer $N$ of
small logarithm to bound the loss from global units.

\begin{lemma}\label{lem:selection}
Fix $K$. For every sufficiently large $S$ there exist a squarefree
integer $D_0$ with $r$ prime factors, all $1\bmod 4$, a nonempty set
$\PP$ of $t$ odd primes, and an integer $N\ge1$ with the following
properties. Write
\[
 P=\prod_{p\in\PP}p,\qquad U=\prod_{p\in\PP}(p-1).
\]
Every $p\in\PP$ splits completely in $K$, satisfies
$p\equiv1\bmod D_0$ and has $p-1\mid N$. Moreover,
\begin{align}
 r-1&\ge 2+2\sqrt{3+2t},                                      \label{eq:mark}\\
 S_K+\tfrac12\log D_0+\log P&\le S,                            \label{eq:rd-budget}\\
 \log D_0+\log N&\ll_K Y(S),\qquad
 \log U\ge S-S_K-O_K(Y(S)).                                   \label{eq:prime-cost}
\end{align}
The prime factors of $D_0 P$ can avoid any prescribed finite set,
with the threshold then allowed to depend on that set.
\end{lemma}

\begin{proof}
Take
\[
 r=\left\lceil10(S/\log S)^{1/3}\right\rceil,\qquad m=16r .
\]
By the prime number theorem in the progression $1\bmod 4$, there
are at least $m$ primes in that progression in
$(m\log m,10m\log m]$ for all large $m$. Let $W$ be the product of
any $m$ of them. We first find an integer $u_0\ge1$ such that
$\log(u_0W)\ll_K r\log r$ and at least $\exp(8r)$ distinct divisors
$d$ of $W$ give primes $1+du_0$ splitting completely in $H$, the
normal closure of $K$.

For this we apply Banks, G\"ulo\u{g}lu and Yeager
\cite[Lemma 5.1]{BGY} to $H/\Q$ and the identity conjugacy class.
We state the specialization being used. There are constants
$0<B<1/100$ and $x_0$, depending on $H$, such that for $x>x_0$
and a squarefree $W$ coprime to $\Delta_H$ satisfying
\[
 q\le x^{(1-B)/2}\quad(q\mid W,\ q\text{ prime}),\qquad
 \sum_{\substack{q\mid W\\q\ {\rm prime}}}\frac1q\le\frac1{60h},
\]
some $1\le u_0\le x^{1-B}$ gives at least
\[
 \frac{\#\{d\mid W:d\le x^B\}}{6h\log x}
\]
divisors $d\mid W$ for which $1+du_0\le x$ is a prime splitting
completely in $H$. Take $x=W^{1/B}$. The coprimality holds eventually,
the largest prime factor is at most $10m\log m$, and the reciprocal
sum is at most $1/\log m$. Thus the lemma applies and counts at
least $2^{16r}/(6h\log x)\ge\exp(8r)$ divisors, since $H$ is fixed
and $\log x\ll_K r\log r$. Also $u_0W\le x$.

We spell out the combinatorial step so that it can be used with
a different supply of split primes. Of the successful $d$, at most
\[
 \sum_{j<r}\binom{16r}{j}\le r(16e)^r
\]
have fewer than $r$ prime divisors. Assign to each remaining $d$ one
of its divisors with exactly $r$ prime factors. There are at most
$\binom{16r}{r}\le(16e)^r$ choices. Hence some $D_0$ is assigned to
at least $\exp(3r)$ distinct $d$ for all large $r$. The corresponding
primes $p=1+du_0$ are distinct. With $N=u_0W$ they satisfy
\begin{equation}\label{eq:divisor}
 p\equiv1\pmod{D_0},\quad p-1\mid N,\quad
 r\log m\le\log D_0<\log p\le\log(1+N).
\end{equation}
In particular all primes used eventually exceed any fixed cutoff.

Order these primes arbitrarily and take the longest initial segment
$\PP$ satisfying \eqref{eq:rd-budget}. Since $\log(1+N)\ll_K
r\log r=o(S)$ and there are at least $\exp(3r)$ candidates, the
segment is nonempty and there is a next prime. Its logarithm bounds
the unused part of the right hand side of \eqref{eq:rd-budget}.
Also $t\le S/(r\log m)$, so
\[
 \log P-\log U\le t/D_0=o(1),\qquad
 \frac{t}{r^2}\le \frac{S}{r^3\log m}\le\frac{1}{100}
\]
for all sufficiently large $S$. For the last inequality,
$r^3\log m/S\to1000/3$. This proves \eqref{eq:mark} and
\eqref{eq:prime-cost} since $r\log r\ll Y(S)$.
\end{proof}

\section{A tower of ray class fields}\label{sec:towers}

We now use only the properties of the chosen primes. This will also
allow us to apply the construction with $K$ varying.

\subsection{An unramified tower with prescribed splitting}
Let $q_1,\ldots,q_r$ be the prime divisors of $D_0$ and put
\[
 F=\Q(\sqrt{D_0}),\qquad
 V_0=\Q(\sqrt{q_1},\ldots,\sqrt{q_r}).
\]
The field $F$ is real quadratic of discriminant $D_0$. Independence
of the square classes gives $\Gal(V_0/F)\simeq(\mathbb Z/2\mathbb Z)^{r-1}$.
This extension is everywhere unramified. At $q_j$ only the factor
$\Q(\sqrt{q_j})$ ramifies, so the ramification index in $V_0/\Q$ is
two, already attained in $F$. Each $q_j$ is $1\bmod 4$, so there is
no ramification at $2$, and all fields are totally real.
For $p\in\PP$ quadratic reciprocity gives $(q_j/p)=(p/q_j)=1$.
Thus $p$ splits completely in $V_0$.

Let $\Sigma$ be the $2t$ primes of $F$ over $\PP$. Write
$\Cl_{F,\Sigma}$ for the ordinary ideal class group modulo the classes
of the primes in $\Sigma$, and $d_2 B=\dim_{\F_2}B/B^2$ for an
abelian group in multiplicative notation. Class field theory and
the theorem on $\Sigma$-units give
\[
 d_2\Cl_{F,\Sigma}\ge r-1,\qquad
 d_2\OO_{F,\Sigma}^{\times}=2+2t .
\]
Indeed the first group surjects onto $\Gal(V_0/F)$, and the free
rank of the second is $1+2t$ with torsion $\{\pm1\}$.
The criterion of Tsfasman and Vl\u{a}du\c{t} \cite[Lemma 9.1]{TV}
requires
\[
 d_2\Cl_{F,\Sigma}\ge 2+2\sqrt{1+d_2\OO_{F,\Sigma}^{\times}},
\]
which is exactly what \eqref{eq:mark} ensures. It gives an infinite
unramified $2$-class field tower over $F$ in which all primes in
$\Sigma$ split completely.

We may take nested layers $T_i$ Galois over $\Q$ with
$[T_i:\Q]\to\infty$ and $\Gal(T_i/\Q)$ a $2$-group. In fact the
successive maximal abelian unramified $2$-extensions with the prescribed
splitting are invariant under all automorphisms of the preceding
layer preserving the set of primes over $\PP$. Starting with $F/\Q$
this proves normality by induction, and all successive degrees are
powers of two. Set
\[
 E_i=KT_i,\qquad e_i=[E_i:K],\qquad n_i=[E_i:\Q]=k e_i .
\]
Since $T_i/\Q$ is Galois, $E_i/K$ is Galois and restriction embeds
$\Gamma_i=\Gal(E_i/K)$ in the $2$-group $\Gal(T_i/\Q)$.
Also $e_i\to\infty$ since $[E_i:\Q]\ge[T_i:\Q]$.
The extension $E_i/KF$ is unramified at all finite places by base
change. Each $p\in\PP$ splits completely in $E_i$, as it splits
completely in both factors. These facts hold regardless of $K\cap T_i$.

\subsection{Ramification and nesting}
For a number field $E$ in which the primes in $\PP$ split completely,
let $A(E)$ denote its ray class field with finite modulus $P\OO_E$
and all real places in the modulus. We use the ray class exact
sequence and conductor criterion in \cite[Lectures 21 and 22]{Suth}.
Put $L_i=A(E_i)$. The modulus is invariant under $\Gamma_i$, so
$L_i/K$ is Galois. Since the finite modulus is squarefree, the
extension $L_i/E_i$ is unramified away from $\PP$ at finite places
and at most tamely ramified above $\PP$. The compositum
$L_i E_{i+1}/E_{i+1}$ is abelian. Away from $\PP$, unramifiedness
at finite places persists under base change. Above $\PP$ the completions
of both $E_i$ and $E_{i+1}$ are $\Q_p$, so the ramification remains
tame. Its conductor therefore divides the defining modulus of $L_{i+1}$.
Thus $L_i\subseteq L_{i+1}$. We can take a strictly increasing
subsequence since $e_i\to\infty$.

The same conductor criterion shows $E_i(\zeta_P)\subseteq L_i$.
At a place over $p\in\PP$ the base completion is $\Q_p$. The inertia
group in a tame abelian extension of $\Q_p$ is a quotient of
$\F_p^\times$, while $\Q_p(\zeta_p)$ already has ramification
index $p-1$. Consequently $L_i/E_i(\zeta_P)$ is unramified at
every finite place. The field $E_i(\zeta_P)$ is unramified at finite
places over $KF(\zeta_P)$ by base change. The latter field is totally
imaginary. This proves the assertion about a common field and gives
\begin{equation}\label{eq:common}
 \rd L_i=\rd(KF(\zeta_P))
       =\rd(KF)\prod_{p\in\PP}p^{\,1-1/(p-1)}
       \le \rd K\sqrt{D_0}\,P\le e^S .
\end{equation}
The equality follows from the tame different exponent $e-1$.
For the inequality $\rd(KF)\le\rd K\sqrt{D_0}$, if $F\not\subset K$
the order generated over $\OO_K$ by an integral basis of $F$ has
relative discriminant $D_0\OO_K$. If $F\subset K$ the inequality
is immediate.

\subsection{The cost of the global units}
Let $n=[E:\Q]$ and write $W_E=(\OO_E/P\OO_E)^\times$. Then
\[
 W_E\simeq\prod_{p\in\PP}(\F_p^\times)^n,\qquad
 |W_E|=U^n,\qquad \exp(W_E)\mid N ,
\]
where $\exp(W_E)$ denotes the group exponent. In the ray class
sequence
\[
 \OO_E^\times\longrightarrow W_E\times\{\pm1\}^{r_1(E)}
 \longrightarrow\Gal(A(E)/E)\longrightarrow\Cl_E\longrightarrow1
\]
let $J_E$ be the image of $W_E$ with all signs positive. The kernel
on $W_E$ is contained in the reduction of the unit group. By the unit
theorem $\OO_E^\times$ has at most $n$ generators including its cyclic
torsion. The reduction therefore has order at most $N^n$, giving
\begin{equation}\label{eq:ray-size}
 (U/N)^n\le |J_E|\le[A(E):E]\le 2^{r_1(E)}h_E U^n .
\end{equation}
In particular if $M_i=[L_i:K]$, then
\begin{equation}\label{eq:size}
 \log M_i\ge n_i\log(U/N)
        \ge k e_i\bigl(S-S_K-O_K(Y(S))\bigr).
\end{equation}
Every irreducible character of $G_i=\Gal(L_i/K)$ lies above a linear
character of the abelian normal subgroup $B_i=\Gal(L_i/E_i)$ and
therefore occurs in an induction of degree $e_i$. We have
$b_i=b(G_i)\le e_i$. Substituting into \eqref{eq:size} proves
\eqref{eq:upper}, and the squeeze with \eqref{eq:lower} proves
\eqref{eq:main}.

\section{A uniform construction for varying base fields}\label{sec:vary}

We prove the upper bound of Theorem~\ref{thm:vary}. We retain the
construction in Sections~\ref{sec:primes} and~\ref{sec:towers} but
replace the application of \cite{BGY}, whose constants depend on $H$.
Set
\[
 r=\left\lceil10\bigl((S/\log S)^{1/3}+\log(2h)\bigr)\right\rceil,
 \qquad m=16r.
\]
Let $W$ be the product of the first $m$ primes congruent to $1\bmod 4$
in $(m\log m,10m\log m]$. For this pair $(K,S)$ we use ERH for
the finite collection
\begin{equation}\label{eq:grh}
 \zeta_{F_d}(s),\qquad F_d=H(\zeta_d),\qquad d\mid W.
\end{equation}
By \cite{ERH}, all zeros of these functions in $0<\Re s<1$ have
real part $1/2$. The theorem quantifies over holomorphic continuations off $s=1$
agreeing with the Dirichlet series on $\Re s>1$, which includes the
usual Dedekind zeta function. See \cite{Check} for the verification
record of the formal statement.
We allow common prime factors of $W$ and $\Delta_H$. The estimates
\[
 \log W\ll r\log r\ll\err(S,h)=o(S),\qquad h\le W,\qquad S\le W
\]
hold eventually. The middle bound for $r\log r$ follows by replacing
the sum inside the ceiling by twice its larger term.

We give crude bounds on the fields in \eqref{eq:grh}. The field $F_d$
is Galois over $\Q$ of degree $n_d\le hd\le W^2$. It is unramified
outside the primes dividing $\Delta_K d$, since unramified local
extensions are closed under compositum. For a ramified rational prime
$p$ of ramification index $e$, the local different exponent is at
most $e-1+e v_p(e)$. Indeed, over the maximal unramified subfield take
an Eisenstein polynomial of a uniformizer. In the derivative evaluated
at the uniformizer the nonzero terms have distinct valuations modulo
$e$, and the leading term has valuation $e-1+e v_p(e)$.
As $e\mid n_d$, summing the local contributions gives
\begin{equation}\label{eq:disc-var}
 \log\rd F_d\le\log|\Delta_K|+\log d+\log n_d
       \ll W^2,\qquad \log|\Delta_{F_d}|\ll W^4 ,
\end{equation}
where $\log|\Delta_K|=kS_K\le hS$.

Put $X_0=W^{10}$ and $z=d X_0$. For the sum over prime ideal powers
$\psi_{F_d}(z)=\sum_{\norm\mathfrak p^a\le z}\log\norm\mathfrak p$,
the prime ideal theorem under ERH
\cite[Theorem 1.1]{GM} gives
\[
 \psi_{F_d}(z)=z+
 O\bigl(\sqrt z\log z\,(\log|\Delta_{F_d}|+n_d\log z)\bigr)
 =z+o(z)
\]
uniformly in $d\mid W$, by \eqref{eq:disc-var} and $z\ge W^{10}$.
All terms whose norm is a rational prime power of exponent at least
two contribute $O(n_d\sqrt z\log z)$, by summing first over
$p\le\sqrt z$. Terms of prime norm above ramified primes contribute
at most $n_d\log(|\Delta_K|d)$. Both bounds are $o(z)$.
Since $F_d/\Q$ is Galois, every remaining rational prime splits
completely, and each contributes at most $n_d\log z$. Hence
\[
 \#\{p\le dX_0:p\text{ splits completely in } F_d\}
 \gg\frac{z}{n_d\log z}\gg\frac{X_0}{h\log W}.
\]
These primes split in $H$ and satisfy $p\equiv1\bmod d$.

Count the pairs $(d,p)$ by the integer $u_0=(p-1)/d\le X_0$.
For some $u_0$ the number of distinct $d$ is $\gg 2^{16r}/(h\log W)$.
This exceeds $\exp(8r)$ for large $S$ because $\log h\le r/10$.
We have $\log(u_0W)\le11\log W\ll\err(S,h)$. We may now start at
the combinatorial step in Lemma~\ref{lem:selection}. The larger $r$
still gives $r^3\log m\ge100S$ for large $S$. Since $S-S_K\ge S/2$
and $\log(1+u_0W)=o(S)$, the initial segment is again nonempty and
has a next prime. Thus \eqref{eq:mark}--\eqref{eq:prime-cost} hold
with $Y(S)$ replaced by $\err(S,h)$ and with absolute constants.
The same ray class construction yields
\[
 \log M_i\ge ke_i\bigl(S-S_K-C\err(S,h)\bigr),\qquad b_i\le e_i.
\]
Taking the inner limit for each pair proves \eqref{eq:moving}.
Together with \eqref{eq:lower} and \eqref{eq:necessary}, this completes
the proof of Theorem~\ref{thm:vary}.

\section{Concentration at the largest degree}\label{sec:rigidity}

We first describe a consequence of the gap between $B_G(b/2)$ and
$|G|$. We will use the following observation. If $J\lhd G$ is abelian
of index $\ell$ and $g\notin J$, then $V=\langle J,g\rangle$ has
$V'=[J,g]$, since $J$ is abelian and $V/J$ is cyclic. Thus
\begin{equation}\label{eq:cyclic}
 |\widehat J^{\,g}|=|J/[J,g]|=\frac{|V^{\ab}|}{[V:J]}
                    \le B_G(\ell/2).
\end{equation}
Each irreducible character of $G$ occurs in an induction from
$\widehat J$, so all degrees are at most $\ell$. For $\theta\in\widehat J$,
restriction of its induction and Frobenius reciprocity give
\[
 \langle\Ind_J^G\theta,\Ind_J^G\theta\rangle_G
     =|\Stab_{G/J}(\theta)|.
\]
Thus the induction is irreducible exactly on the free orbits. Each free orbit
gives a distinct irreducible character of degree $\ell$, by the same
restriction formula. Its mass $\ell^2/|G|$ equals the proportion
$\ell/|J|$ of $\widehat J$ in that orbit. Conversely, every irreducible
character of degree $\ell$ occurs in such an induction by reciprocity and
equality of degrees. Taking a union over the nonidentity cosets gives
\begin{equation}\label{eq:nonfree}
 \pl_G\{\chi(1)<\ell\}\le \frac{\ell^2 B_G(\ell/2)}{|G|}
 \qquad(\ell\ge2).
\end{equation}
In particular, if the right hand side is less than one then $b(G)=\ell$.

\begin{proposition}\label{prop:rigid}
There is an absolute $C_1$ such that if $b=b(G)\ge2$ and
\begin{equation}\label{eq:small-half}
 |G|>\exp(C_1\sqlog b)\, B_G(b/2),
\end{equation}
then $G$ has a unique abelian subgroup of index $b$, and this
subgroup is characteristic.
\end{proposition}
\begin{proof}
Let $A$ be as in Proposition~\ref{prop:sections}. Set $B_*=B_G(b/2)$.
Choose $P_*=\exp(C_2\sqlog b)$, with $C_2$ absolute and large enough
to bound all three of $m=[G:A]$, the number of subgroups containing
$A$, and the factor multiplying $|V^{\ab}|$ in \eqref{eq:fixed}.
Choose $C_1$ so that \eqref{eq:small-half} ensures
$|G|>2bP_*^4B_*$.

Some subgroup $J$ is the stabilizer of at least $|A|/P_*$
characters of $A$. Hence $|\widehat A^J|\ge |A|/P_*$ and
$[G:J]\le b$. In fact $[G:J]>b/2$, since otherwise
\eqref{eq:fixed} would give $|A|/P_*\le P_*B_*$.
For $g\notin J$ set $V=\langle J,g\rangle$, of index at most $b/2$.
Because $\widehat A^V=\widehat A^J\cap\widehat A^{\,g}$,
the product formula for two subgroups of $\widehat A$ gives
\[
 |\widehat A^{\,g}|\le P_*|\widehat A^V|\le P_*^2 B_*.
\]
There are at most $m$ cosets of $A$ to consider. Thus fewer than
half the characters of $A$ are fixed by at least one element outside $J$.
Every remaining character has stabilizer contained in $J$ and of
index at most $b$ in $G$. Such a stabilizer must be $J$, since a
proper subgroup of $J$ has index greater than $b$ in $G$.

It follows that $\widehat A^J$ contains more than half of $\widehat A$,
so it is all of $\widehat A$. Therefore $J=C_G(A)$, since the
centralizer fixes every character and $J$ itself is a stabilizer.
In particular $J$ is characteristic and $A\le Z(J)$.

Suppose $J$ is nonabelian. In its regular representation the nonlinear
constituents account for the proportion $1-1/|J'|\ge1/2$ of the
dimension. The central characters on $A$ are uniform, since the
restriction to $A$ is a multiple of its regular representation.
Thus there is a nonlinear $\psi\in\Irr(J)$ whose central character
on $A$ has stabilizer exactly $J$ in $G$. The stabilizer of $\psi$
must then be $J$. As $J$ is normal, the distinct conjugates in the
restriction of $\Ind_J^G\psi$ show that it is irreducible. Its degree
is at least $2[G:J]>b$, a contradiction. Thus $J$ is abelian, and
induction implies $b\le[G:J]$, giving equality.

If another abelian subgroup $P$ of index $b$ contains $g\notin J$,
then
\[
 |A|/b\le |A\cap P|\le |C_A(g)|=|\widehat A^{\,g}|\le P_*^2B_*.
\]
The equality follows by taking the kernel and cokernel of the
endomorphism $a\mapsto a^{-1}a^g$ of $A$. This contradicts the
chosen lower bound on $|G|$. Hence $P=J$.
\end{proof}

\subsection{The arithmetic threshold}
Suppose $\lambda\le2-\varepsilon$. Then $b\le2\log M$, and
\eqref{eq:uniform} gives, for $b\ge2$,
\[
 \log B_G(b/2)\le(\lambda/2+o(1))\log M .
\]
Indeed one may first fix $\eta$ in \eqref{eq:uniform} and then let
$\eta\to0$. Since $\sqlog b=o(\log M)$ uniformly,
\eqref{eq:small-half} holds for large $M$. Applying
Proposition~\ref{prop:rigid} and \eqref{eq:nonfree} with $\ell=b$
proves the first assertions of Theorem~\ref{thm:rigidity}. For $b=1$
they hold with $J=G$ and zero exceptional mass.

\subsection{The exponent on the constructed towers}
Fix $K$, take $S$ sufficiently large, and retain the notation of
Section~\ref{sec:towers}. Discard layers with $e_i<2$. Applying
\eqref{eq:elementary} to $L_i/E_i$ and using \eqref{eq:size} gives
\begin{equation}\label{eq:asymp-M}
 \log M_i=ke_i\bigl(S+O_K(Y(S))\bigr).
\end{equation}
Apply \eqref{eq:nonfree} to $B_i\lhd G_i$ of index $e_i$ and use
\eqref{eq:cost}. We obtain
\[
 \pl_{G_i}\{\chi(1)<e_i\}\le
 \frac{e_i^2 B_{G_i}(e_i/2)}{M_i}
 \le M_i^{-1/2+O_K(Y(S)/S)}.
\]
In particular $b_i=e_i$.

For the reverse inequality take a subgroup of order two in the
nontrivial $2$-group $\Gamma_i$ and let $E_i^*$ be its fixed field
in $E_i$. The primes in $\PP$ split completely in $E_i^*$.
The extension $A(E_i^*)E_i/E_i$ is abelian with conductor dividing
the modulus defining $A(E_i)$, by the same local argument as for
nesting. Thus $A(E_i^*)\subseteq L_i$. The subgroup
$V=\Gal(L_i/E_i^*)$ has index $e_i/2$ in $G_i$ and an abelian quotient
of order at least $(U/N)^{ke_i/2}$ by \eqref{eq:ray-size}.
Using the first inequality of \eqref{eq:two} gives
\[
 \pl_{G_i}\{\chi(1)<b_i\}\ge\alpha_{G_i}(e_i/2)
 \ge \frac{e_i}{2M_i}(U/N)^{ke_i/2}
 \ge M_i^{-1/2-O_K(Y(S)/S)} .
\]
This proves \eqref{eq:sharp-tail}.

\subsection{Failure of concentration at the endpoint}
Over $\Q$ take $S\to\infty$ and choose a layer $L$ with $e_i\to\infty$
from each of the constructed towers. We may avoid $2$ and $3$ in
$D_0P$. Then $L/\Q$ is unramified at $2$ and $3$ by \eqref{eq:common}
and the construction. Let $B$ be the splitting field of $X^3-2$.
It has Galois group $S_3$ by Eisenstein's criterion and the nonsquare
discriminant $-108$, and is unramified outside $2,3$. The intersection
$B\cap L$ is unramified at all finite primes of $\Q$, hence is $\Q$
by Minkowski's theorem. Therefore
\[
 \Gal(BL/\Q)\simeq S_3\times\Gal(L/\Q),\qquad
 [BL:\Q]=6M,\qquad b(BL/\Q)=2b(L/\Q).
\]
The discriminants are coprime, so $\rd(BL)=\rd B\,\rd L$.
Equations \eqref{eq:rd-budget}, \eqref{eq:prime-cost} and
\eqref{eq:common} give $S_L=S+O(Y(S))$, since
$\sum_{p\in\PP}(\log p)/(p-1)\le S/D_0=o(1)$.
With the actual root discriminant of $BL$ as bound,
\eqref{eq:asymp-M} now gives $\lambda\to2$.
Under Plancherel measure on a direct product the two degrees are
independent and multiply. The degrees of $S_3$ are $1,1,2$, so its
top mass is $2/3$. By \eqref{eq:sharp-tail} the mass below the top
degree of $\Gal(BL/\Q)$ tends to $1/3$, as claimed.

\end{document}